\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1.06in,vmargin=1.05in,includefoot,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{15,66,88}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Counting unlabeled cubic graphs in polynomial time},
  pdfauthor={Lucas Wolff},pdfsubject={Enumerative combinatorics}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\soft}{\widetilde{O}}
\newcommand{\xx}{\mathbf{x}}
\newcommand{\dd}{\mathbf{d}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\begin{center}
{\LARGE\bfseries Counting unlabeled cubic graphs\\[2pt] in polynomial time\par}
\medskip
{\large Lucas Wolff}
\end{center}
\begin{abstract}
We compute the total and connected counts of unlabeled simple cubic
graphs at every order through $n$ in deterministic $\soft(n^3)$ bit
operations. This proves the degree-three case of Pak's Conjecture~1.5.
For all sufficiently large even $n$, a single connected cubic graph
on $n$ vertices can realize $\exp(\Theta((\log n)^2))$ automorphism
cycle types. To avoid listing them we sum over cycle multiplicities
in Burnside's lemma. We absorb a permutation cycle into its
neighbor's weight when one edge orbit uses all three incidences at
each of its vertices.
Only interactions along doubling chains remain.
Histograms on these chains give polynomial time
for maximum degree at most three with fixed vertex types, edge colors
and local incidence constraints. For uncolored graphs with fixed
degree bound $\Delta\ge3$ the method uses
$\exp(O_\Delta((1+\log n)^{\pi(\Delta-1)}))$ bit operations, where $\pi$
counts primes. A second proof gives the faster cubic bound by formal
Gaussian moments and one bivariate product per chain position.
\end{abstract}

\section{The problem and the two algorithms}\label{sec:intro}

How many cubic graphs are there on six vertices? Their complements
are 2-regular, hence two triangles or a six-cycle. On six labels
these give $\binom63/2=10$ copies of $K_{3,3}$ and $5!/2=60$ triangular
prisms. How can we count each isomorphism class once without listing them all?

All graphs are finite, simple and undirected. Let $u_j$ count unlabeled
cubic graphs (degree three at every vertex) on $j$ vertices and $c_j$
the connected ones. Set $u_0=1$, $c_0=0$. Simplicity and the degree sum
rule out positive orders below four and all odd orders.

\begin{theorem}\label{thm:cubic}
Given $n\ge1$, both lists $(u_j)_{0\le j\le n}$ and
$(c_j)_{0\le j\le n}$ can be computed exactly in deterministic
$\soft(n^3)$ bit operations.
\end{theorem}

We use a multitape Turing machine with unary input $n$ and binary
output. Here $\soft{}$ hides factors polynomial in $\log(n+2)$.
At $n=0$ only the two constants are needed.

Pak~\cite[\S\S1.2--1.3, Conjecture~1.5]{Pak} asks for polynomial time
in $n$ for the number of unlabeled $k$-regular graphs on $n$ vertices,
including disconnected graphs, for each fixed $k\ge1$. As Pak notes,
degree one gives a unique perfect matching up to isomorphism at each
even order and degree two gives partitions into parts of size at least
three. Theorem~\ref{thm:cubic} answers the question for $k=3$.
For fixed $k\ge4$ our general bound is quasipolynomial.

\paragraph{The cost of listing.}
A generator such as~\cite{BGM} outputs one representative per class.
Even for connected graphs $c_{2m}=\exp(\Theta(m\log m))$. Join the two consecutive
halves of a fixed $2m$-cycle by a matching. At least $m!-2(m-1)!$
bijections avoid the two boundary edges. Each class accounts for at most
$2m\cdot3\cdot2^{2m-2}$ such graphs. A Hamilton traversal fixes the
labels, with $2m$ starts, three first steps and at most two choices
per later step. Recording three neighbors per
vertex gives the upper bound. Both lists together need only
$\Theta(n^2\log(n+2))$ bits.

Burnside's lemma averages the number of graphs fixed by a vertex
permutation. This number depends only on the cycle type, the list of
multiplicities of all cycle lengths. Even a single connected cubic graph
can have superpolynomially many such types among its automorphisms
(Proposition~\ref{prop:many}). We sum over multiplicities as we need them.

\paragraph{Why degree three helps.}
Consider a cubic graph on six vertices fixed by a permutation with
cycles of lengths $1,2,3$. Each vertex of the 2-cycle needs a neighbor on
the 3-cycle. Iterating the permutation on one such edge gives all
six edges between the cycles. This fills the degrees on the 2-cycle,
so the fixed point must join the whole 3-cycle, giving $K_{3,3}$.

In general, an edge between cycles of lengths $i\le j$ forces an
orbit using $j/g$ incidences per vertex at length $i$ and $i/g$ at
length $j$, where $g=\gcd(i,j)$. The coprime pair $(i/g,j/g)$ is therefore
$(1,1)$, $(1,2)$, $(1,3)$ or $(2,3)$. In the last two cases we can
absorb the shorter cycle into its only neighbor's weight. Since we sum
over all multiplicities, we can add it there without reserving it in advance.
The remaining lengths form separate chains $b,2b,4b,\ldots$ for odd $b$.
Just before settling length $i$, we sum over the number of surviving
$2i$-cycles. Afterwards we need only the vertex total and the numbers
of $2i$-cycles of each used degree.

Section~\ref{sec:common} gives the orbit rules and recovers connected
counts. Section~\ref{sec:hist} develops this histogram algorithm.
For Theorem~\ref{thm:cubic} go directly from Section~\ref{sec:common}
to Sections~\ref{sec:mom}--\ref{sec:bits}, where a formal average
lets us sum all multiplicities at once. Neither proof uses computed data.

\paragraph{Earlier work.}
Read~\cite{Read} studied locally restricted graphs.
Parthasarathy~\cite[\S4]{Parth} counted unlabeled simple graphs by degree
partition using a product over permutation cycles.
Robinson~\cite{Robinson} proposed selecting cubic graphs by requiring
both minimum and average degree three~\cite[\S6]{WormaldII}.
Robinson and Wormald~\cite{RW} reported two methods, one reaching
40 vertices. We make no claim about their asymptotic cost.
Howroyd~\cite{Howroyd} suggested applying Burnside's lemma to unlabeled
degree-sequence counts. For labeled graphs of fixed degree,
Gessel~\cite[Corollary~11]{Gessel} proves P-recursiveness. Starting
with fixed values past any zeros of the leading polynomial, the recurrence
takes polynomial bit time by the count bound in Section~\ref{sec:euler}.

Cheng and Xu~\cite[Theorems~3.2, 4.1 and 5.3]{CX} use histograms of
whole permutation cycles and residual degrees. For fixed degree $k$
they obtain $\exp(O_k(\sqrt n))$ bit time. Zhu~\cite[Theorem~5.2,
(14)]{Zhu} counts connected graphs with a prescribed joint-degree matrix
in bit time
\[
   \exp\!\left(O_\Delta\!\left((1+\log n)^{\pi(\Delta-1)+1}\right)\right)
\]
for fixed maximum degree $\Delta\ge3$. Taking only the edge count
$J_{33}=3n/2$ nonzero for even $n\ge4$ gives $\exp(O((1+\log n)^2))$
for connected cubic graphs. Applying the multiset product of
Section~\ref{sec:euler} across orders gives the same bound for both
lists, as in Zhu's bounded-degree case~\cite[\S6.1]{Zhu}.

Both works share states across cycle types. Zhu's Algorithm~4, lines 2--5,
still initializes the computation by visiting each candidate type.
Summing multiplicities during the calculation avoids this initial
enumeration, addressing the question in~\cite[\S9]{Zhu}.

\section*{Methodology}
\addcontentsline{toc}{section}{Methodology}
This project grew out of earlier work with GPT-6 Astra and GPT-6.2 Astra.
Neither model contributed directly to the mathematical results, programs
or text presented here.
The author directed a study of how methods in computational complexity
transfer between problems and commissioned the investigation of cubic
graph counting and the subsequent reviews.

OpenAI Codex agents running GPT-6.3 Astra developed both algorithms,
formulated and proved Theorems~\ref{thm:cubic} and~\ref{thm:hist} and
Proposition~\ref{prop:many}. They wrote the manuscript and programs,
surveyed the literature and prepared the references.

GPT-6.3 Astra, Gemini~4 Neon, Gemini~4 Carbon, Claude Fable~5.2 and
Claude Opus~5.5 reviewed the mathematics and its relation to prior work.
GPT-6.3 Astra led the editorial revision following a further round
of independent AI reviews.

\smallskip
\noindent\emph{Computations and data access.}
The agents used Python and C++ to compute the counts and compare them
with published values. Two related modular programs using three sets
of primes agreed through 1000 vertices. The checks in
Section~\ref{sec:finite} test the implementations. Neither proof depends
on computed counts. The \href{https://github.com/LucBefpon/unlabeled-cubic-graphs/releases/download/v1.0.0/cubic-supplement.zip}{supplement (ZIP)} contains
the programs, counts and instructions. See
\mbox{\url{https://github.com/LucBefpon/unlabeled-cubic-graphs/tree/v1.0.0}}.

\section{Two common ingredients}\label{sec:common}

\subsection{Graphs fixed by a permutation}\label{sec:orbit}
Fix finite sets of vertex types and colors for present edges.
Isomorphisms preserve each type and color. A vertex
of type $c$ must have an allowed \emph{profile} $\dd\in\A_c$, where
$d_{c',e}$ counts its neighbors of type $c'$ joined to it by color $e$.
Each list $\A_c$ is fixed and finite, with $\sum d_{c',e}\le\Delta$.
For Theorem~\ref{thm:cubic} use one type, one color, the single
profile $(3)$ and no extra marks.

Use $z$ for vertices. Optional marks $\xx$ are $v_c$ for type populations,
$w_{cc'e}=w_{c'ce}$ for edge counts and $p_{c,\dd}$ for populations of
final profiles within a type. Count an edge once even when $c=c'$.
The ordinary series $U(z,\xx)$ counts all allowed isomorphism classes
by these statistics and $C(z,\xx)$ the nonempty connected ones.
Write $U_j=[z^j]U$, $C_j=[z^j]C$, set omitted marks to one and work
modulo $z^{n+1}$.

In the sum of fixed counts over permutations of $j$ labels, each
labeled graph occurs once per automorphism. The orbit size times the stabilizer size is $j!$,
so dividing by $j!$ leaves one copy of each class's monomial. In the opening example $10\cdot72=60\cdot12=6!$.

Types and profiles in a fixed graph are constant on each permutation
cycle. For multiplicities
$\mathbf m=(m_{i,c})$ of cycles of length $i$ and type $c$, let
$\Phi(\mathbf m)$ count the allowed fixed edge assignments with their
edge and profile marks. Use \emph{distinguishable} cycles with positions
numbered once and for all. Then
\begin{equation}\label{eq:cycle}
  U(z,\xx)=\sum_{\mathbf m}\Phi(\mathbf m)
  \prod_{i,c}\frac{1}{m_{i,c}!}
       \left(\frac{(zv_c)^i}{i}\right)^{m_{i,c}} .
\end{equation}
Indeed, the number of permutations with $m_i=\sum_c m_{i,c}$ cycles of
length $i$ for each $i$ is $j!/\prod_i (i^{m_i}m_i!)$, by writing cycles
in a row and removing rotations and their order within each length.
The multinomial for assigning types replaces $m_i!$ by $\prod_c m_{i,c}!$.
For ordinary cubics each cycle of length $i$ thus brings a factor
$z^i/i$, with a single divisor $m_i!$ for the whole length.

Henceforth a cycle, unless qualified, is a permutation cycle.
Each orbit on unordered pairs is absent or \emph{selected} in one color.
Its \emph{cost} at a cycle is the degree it uses per vertex there.
The following rules also appear in~\cite[\S2.2, Lemma~2.1 and (2.4)]{CX}.
\begin{itemize}
\item Inside a cycle of length $i$, each distance
$1,\ldots,\lfloor(i-1)/2\rfloor$ gives one orbit of $i$ edges of cost
two. Only antipodal pairs can be swapped by a cyclic shift, giving one
more orbit of $i/2$ edges of cost one for even $i$. Thus $i=1$ gives
none and $i=2$ only this last orbit.
\item Between distinct cycles of lengths $i,j$, put $g=\gcd(i,j)$.
Advancing both positions has period $\operatorname{lcm}(i,j)=ij/g$,
giving $g$ orbits distinguished by position difference modulo $g$.
Dividing the orbit size by each length gives costs
\begin{equation}\label{eq:cost}
                 j/g\ \text{at }i,\qquad i/g\ \text{at }j .
\end{equation}
In particular two distinct cycles of the same length $i$ have $i$
possible orbits, each a matching.
\end{itemize}
Each cost is charged in the coordinate for the opposite type and edge
color. Each chosen orbit gives the corresponding $w$ to its number of
edges. A cycle of type $c$ finished with profile $\dd$ contributes
$p_{c,\dd}^{\,i}$. For a set of $g$ interchangeable choices of orbit
with the same size and costs, the weight for taking $k_e$ orbits of each
color, $K=\sum_e k_e\le g$, is
\begin{equation}\label{eq:multi}
              M(g,\mathbf{k})=\frac{g!}{(g-K)!\prod_e k_e!}.
\end{equation}
This counts the actual distinct orbits, with absence included, and also
applies to the non-antipodal internal orbits.

\subsection{Connected counts after averaging}\label{sec:euler}
We give the marked version of the conversion in~\cite[\S6]{CX}.
Taking or adjoining components preserves all profiles, and the marked
statistics add. Thus each class is a multiset of connected classes.
If $X_H$ is the full monomial of a nonempty connected class $H$,
then $U=\prod_H(1-X_H)^{-1}$. The product
is formal since $z$ divides each $X_H$. With $B=\sum B_j z^j=z(\partial U/\partial z)/U$
we get, for $j\ge1$,
\begin{equation}\label{eq:euler}
 B_j=jU_j-\sum_{a=1}^{j-1} B_a U_{j-a}
    =\sum_{d\mid j}d\, C_d(\xx^{\,j/d}).
\end{equation}
The first equality comes from $BU=z\,\partial U/\partial z$ and $U_0=1$.
The second follows by differentiating each factor and expanding its
geometric series. Raise \emph{every} extra variable to the indicated
power. Computing $B_j$, subtracting the terms $d<j$ and dividing exactly
by $j$ recovers $C_j$. Testing connectivity on permutation cycles
would fail, for example when the permutation exchanges two copies of
$K_4$ and the quotient is connected.

Each polynomial has polynomially many coefficients since the number of
markers is fixed and their degrees are $O(n)$. Even the total labeled
count is $(n+2)^{O(n)}$, by specifying types and lists of at most
$\Delta$ colored neighbors. Both expressions in~\eqref{eq:euler} show
that $0\le B_j\le jU_j$ coefficientwise. Thus all intermediate integers
have $O(n\log(n+2))$ bits. Conversion takes polynomial bit time, with
$O(n^2)$ integer operations in the unmarked case.

\section{Summing multiplicities with histograms}\label{sec:hist}

For cubic graphs a joining orbit of cost three leaves no room for
another edge at that end. We need the analogous threshold for a
profile. How large can one entry be if we reserve one incidence for
another edge? Following Zhu~\cite[(15)]{Zhu}, let $x,y$ range over
profile coordinates $(c',e)$, let $\mathbf e_x$ be the unit vector
at $x$, and put
\[
  \beta=\max_{\substack{c,\,\dd\in\A_c\\x,y,\,d_x>0}}
          (\dd-\mathbf e_x)_y,\qquad
  h=\max(2,\beta),\qquad r=\pi(h),
\]
with empty maximum zero and $\pi(h)$ the number of primes at most $h$.
Every entry is at most $h+1$. An entry $h+1$ forces the others to
vanish, since subtracting elsewhere would leave $h+1$. We keep
$h\ge2$ so that two is always among the primes we use. For cubics
$\beta=h=2$ and $r=1$.

\begin{theorem}\label{thm:hist}
For $n\ge1$ and fixed types, colors and allowed profiles as in
Section~\ref{sec:orbit}, the full coefficient arrays of $U$ and $C$
through $n$ vertices are computable in deterministic bit time
\begin{equation}\label{eq:general}
                   \exp\!\left(O((1+\log n)^r)\right).
\end{equation}
The constant depends only on the fixed data. For $\Delta\ge3$ one may
replace $r$ by $\pi(\Delta-1)$. In particular the time is polynomial
for maximum degree at most three, or more generally for $\beta\le2$.
\end{theorem}

At $n=0$ we have $U_0=1$, $C_0=0$. For $\Delta\ge3$ we have
$h\le\Delta-1$. For $\beta\ge2$ the power of $1+\log n$ drops by one
from $\pi(\beta)+1$ in~\cite[Theorem~6.2]{Zhu}. That theorem already
gives polynomial time at $\beta=1$, and $\beta=0$ forces degree at most
one. Zhu's two-color example $(2,2)$~\cite[p.~35]{Zhu} also has
$\beta=2$. Ordinary quartics have
$\beta=3$.

For uncolored graphs use degree as type, allowing at type $d$ all
profiles of sum $d$, $0\le d\le\Delta$. This typing is unique and
preserved under every isomorphism. Here $\beta=\Delta-1$
for $\Delta\ge3$, saving one power also in~\cite[Theorem~5.2]{Zhu}.
Reading the type or edge marks lets us prescribe degree populations
or a joint-degree matrix $J$, in which
$J_{dd'}$ counts edges of endpoint degrees $d,d'$. For $d>0$ the
population is $(2J_{dd}+\sum_{d'\ne d}J_{dd'})/d$. The total order or
the number of isolates supplies the missing population. With general
decorations, two inequivalent decorations of the same underlying
graph count as distinct classes.

\subsection{A cycle that can be removed}\label{sec:attach}

If either cost in~\eqref{eq:cost} exceeds $h+1$, no join is possible.
Suppose a joining orbit costs $h+1$ at one end and is selected. The costs are
coprime, so we can write the lengths as
\[
        i=ag,\qquad j=(h+1)g,\qquad 1\le a\le h,\quad \gcd(a,h+1)=1 .
\]
At the shorter cycle the orbit uses $h+1$ units in one coordinate.
By the observation above it accounts for the entire profile. That cycle
has no other incident orbit, internal or external. Its longer neighbor
cannot itself be the shorter end of another such orbit, since it already
has a positive cost. Remove all these shorter cycles simultaneously. We
call the others survivors.

\begin{lemma}\label{lem:attachment}
To compute $U$, sum over survivor multiplicities with the cycle factors
of~\eqref{eq:cycle}. Keep the internal choices and allow joins between
survivors only when both costs are at most $h$.

At each individual survivor of length $j$ and type $c'$ with $h+1\mid j$,
sum over one count $k\ge0$ for \emph{each} triple $(a,c,e)$ with
$1\le a\le h$, $\gcd(a,h+1)=1$ and $\dd=(h+1)\mathbf e_{c',e}\in\A_c$.
This group attaches $k$ removed cycles of length $i=aj/(h+1)$ and
type $c$ in color $e$. Charge $ka$ in coordinate $(c,e)$ of the
survivor and use the factor
\begin{equation}\label{eq:attach}
 \frac{1}{k!}\left(\frac{(zv_c p_{c,\dd})^i}{a}\,
                         w_{cc'e}^{\,aj}\right)^k .
\end{equation}
Require the total profile of each survivor to be allowed, with the usual
edge and profile marks for survivor choices. Count all vertices,
including attachments, toward the cutoff.
\end{lemma}

\begin{proof}
For each length and type with $m$ distinguishable cycles, first choose
its set of $s$ survivors. Make all these choices before allocating any
removed cycle, ordering survivors by their inherited labels. Partition
the remaining $m-s$ labels into groups indexed by individual surviving
neighbor and color. For fixed group sizes $k_1,k_2,\ldots$ the two steps
give $m!/(s!\prod_\nu k_\nu!)$ choices. The $m!$ cancels in
\eqref{eq:cycle}. Each removed cycle has $g$ choices of joining orbit,
each of $ij/g=aj$ edges. Its factor $1/i$ therefore becomes $1/a$.

Conversely these data recover every original multiplicity as the
survivor count plus the group sizes for that length and type.
Since~\eqref{eq:cycle} sums over these multiplicities, the groups need
no prior supply of shorter cycles. Each selection has a unique
decomposition with the same order and marks.
\end{proof}

In the $K_{3,3}$ example of Section~\ref{sec:intro}, the 3-cycle
survives. The fixed point and the 2-cycle attach at costs one and two.
Thus the contribution of type $(1,2,3)$ is
$(z^3/3)\,z\,(z^2/2)=z^6/6$.

At type $(1^5,3)$ the 3-cycle needs one or three fixed neighbors.
Three would strand the other two fixed vertices. Thus one attaches
to the triangle and the other four form a $K_4$. The five choices
of the attached label give
$5z^8/(3\cdot5!)=(z^4/4!)\,(z^3/3)\,z$.

For connected graphs and prime $\Delta$, Zhu~\cite[Proposition~3.2 and
Corollary~3.3]{Zhu} already identifies the independence and single
neighboring cycle of vertices on the lower of two $\Delta$-adic levels.
Lemma~\ref{lem:attachment} uses only local costs and performs the
weighted sum also for disconnected graphs.

\subsection{Which lengths must be remembered?}\label{sec:window}

Let $2=p_1<\cdots<p_r$ be the primes at most $h$. Write
\begin{equation}\label{eq:base}
       i=b\prod_{\nu=1}^r p_\nu^{u_\nu},\qquad
       \gcd(b,p_1\cdots p_r)=1 .
\end{equation}
Two survivors joined by a selected orbit have the same $b$, since
both reduced lengths $i/g,j/g$ are at most $h$. Also
$p_\nu^{|u_\nu(i)-u_\nu(j)|}$ divides one reduced length, so the
exponent gap is at most $L=\lfloor\log_2 h\rfloor$.
For cubics the lengths are equal or consecutive on a doubling chain.
Group each survivor with its attachments. By Lemma~\ref{lem:attachment}
the factorial for each length and type has already split into separate
survivor and group factorials. Thus $U=\prod_b U^{(b)}$, where
$U^{(b)}$ uses survivors of base $b\le n$ with all their attachments.
At $(1^5,3)$ the four surviving fixed points contribute in base 1
and the fifth in base 3.

Fix $b$ and sweep only the exponent of two. Slice $d$ holds all
lengths of this base up to $n$ with $u_1=d$, hence at most
$(1+\lfloor\log_2 n\rfloor)^{r-1}$ lengths as the other exponents vary.
For $h=3$, $b=1$, $n=18$ the first two slices are
$1,3,9$ and $2,6,18$.

Process slices in increasing order. While $d$ is current, keep slices
$d,\ldots,d+L$. A survivor is \emph{live} from introduction until
processed. A state $S$ records the charged monomial, including vertex
order $v$, and the histogram with cells
\[
 H(i,c,\dd)=\#\{\text{live length-$i$ cycles of type $c$ with
                         used profile $\dd$}\}.
\]
For unmarked cubics $h=2$, so the state is $v$ and four counts (used
degrees zero through three) at each of $b2^d,b2^{d+1}$. Discard $v>n$
and profiles of sum above $\Delta$. Only final profiles need be allowed.

\paragraph{Invariant.}
Fix the base, slice and step (one length-type introduction or one round).
Every choice incident to a processed survivor is settled. A live member's
used profile records exactly the charges from processed survivors.
Its internal orbits, its attachments and all joins between live members
remain undecided. Let $W(S)$ sum the weights of all histories reaching
$S$, including the monomial recorded in $S$. A completion specifies
all remaining choices, including future introductions within the budget
$n-v$. Let $K(S)$ sum the remaining weights of the completions of
\emph{one} such history. We maintain
\[
                  \sum_S W(S)K(S)=U^{(b)}\pmod{z^{n+1}}.
\]

\paragraph{Introduce.}
Start with the empty state of weight one. Introduce slices $0,\ldots,L$,
treating out-of-range slices as empty. For each length and type in turn,
sum over every survivor count $s$ within budget, putting $s$ members
in the zero-profile cell and charging their factor in~\eqref{eq:cycle}.

\paragraph{Process.}
Use $n$ rounds per slice to synchronize all states. Pass a state
unchanged if slice $d$ is empty. Otherwise take the first nonempty
cell \emph{of slice $d$} in a fixed order. In each realization
take one member, say the least labeled, as source and subtract it
from its cell. There is no multiplicity factor.

Sum over its internal orbits, attachments and joins to live members
within the remaining degrees. Charge~\eqref{eq:attach} now, including
the vertices. Any live cell with both costs in~\eqref{eq:cost} at
most $h$ is eligible, including the rest of the source cell. Earlier slices are settled. The exponent gap excludes
unintroduced slices.

In each eligible cell of size $N$ after subtraction, sum over recipient
counts $q_{\mathbf k}$ for the nonzero joining patterns $\mathbf k$
in~\eqref{eq:multi}. For $Q=\sum q_{\mathbf k}\le N$ use
\begin{equation}\label{eq:recipient}
  \frac{N!}{(N-Q)!\prod_{\mathbf{k}}q_{\mathbf{k}}!}
          \prod_{\mathbf{k}}M(g,\mathbf{k})^{q_{\mathbf{k}}}.
\end{equation}
The multinomial assigns patterns, including $N-Q$ empty ones,
and~\eqref{eq:multi} chooses orbits. Allocate from this one histogram
before moving any recipient. Charge both ends by~\eqref{eq:cost},
record the edge marks and update the recipient cells. Check the
source's final profile, charge its marker and forget the source.

\paragraph{Merge and advance.}
After each step sort by state and sum equal keys. Each active round
processes one current member and recipient moves preserve lengths.
Thus $n$ rounds empty slice $d$ in every state. Drop it, introduce
slice $d+L+1$ and continue through $d=\lfloor\log_2(n/b)\rfloor$.

\paragraph{Examples.}
For cubic graphs on six fixed points the first point joins
three of the other five. Formula~\eqref{eq:recipient} gives $\binom53=10$ choices,
with no factor of six.

Two fixed points and a 2-cycle start with weight $z^4/(2!\cdot2)$.
The first fixed point joins all other vertices, leaving both remaining
cycles at used degree one. The second also joins the 2-cycle, raising
its used degree to two. In the next slice the antipodal edge completes $K_4$.

\paragraph{Proof of the invariant.}
As in whole-cycle elimination~\cite[Theorem~3.2]{CX}, match live members
cell by cell in any two histories of $S$, aligning cyclic positions.
This matches complete assignments of the undecided choices with equal
costs and marks, even if the order of revealing them differs. Every
old edge has a processed endpoint, so no new edge can repeat it.
Later profile tests use only the recorded charges and new choices.
Thus $K(S)$ is well defined and merging preserves the sum.

Initially the identity follows from Lemma~\ref{lem:attachment}. Introduction
partitions completions by multiplicity. Processing partitions them
by the choices at the specified member. Formula~\eqref{eq:recipient}
counts each assignment once.
These steps preserve the stated conditions, and vertex order never
decreases. An empty slice forces the identity step. At termination
$K(S)=1$, so summing by monomial gives $U^{(b)}$.

\subsection{State count and integer sizes}\label{sec:hcost}

Keeping only $L+1$ slices leaves $r-1$ free exponents. With fixed
types and bounded profiles this gives $O((1+\log n)^{r-1})$ cells.
Each count is at most $n$ and the monomial has a fixed number of
exponents of size $O(n)$. Thus the state count per stage is at most
\[
   (n+1)^{O((1+\log n)^{r-1})}=\exp\!\left(O((1+\log n)^r)\right).
\]
There are $O(n)$ length-type introductions, with at most $n+1$ choices
each, and at most $n$ nonempty slices across all bases, since each
length occurs once. Each slice takes $n$ rounds. A specified cycle
has only boundedly many eligible lengths, since their ratios come
from fixed reduced costs. At most $\Delta$ recipients can be touched.
The patterns, internal counts and attachment group sizes are bounded,
so processing a survivor has bounded branching after aggregation.

For exact computation, store a weight at current vertex count $v$
multiplied by $v!$. A group of $k$ survivors of length $i$ has
denominator $i^k k!$, dividing $(ik)!$ by the permutation count.
An attachment group has denominator $a^k k!$ dividing $i^k k!$.
Consequently the product $D$ of all new denominators in a step
adding $t$ vertices divides $t!$ by the multinomial formula.
Multiply the old integer by
\[
                        \frac{(v+t)!}{v!\,D}
\]
and the integer orbit weights. This is exact, also when $t=0$.
Combining two base products of vertex counts $v,w$ uses the extra factor
$\binom{v+w}{v}$. Reject excess vertex counts before updating.

To bound even a merged sum, expand it into histories. Across any
retained product the introductions give at most $(n+1)^{O(n)}$ choices.
At most $n$ survivors are processed, with bounded branching at each.
The integer orbit weights at each step multiply to at most $(n+1)^{O(1)}$, since each multinomial selects
boundedly many items among at most $n$. The factorial scalings telescope
to at most $n!$ per history, including base products. Thus sums,
temporary products and denominators have $O(n\log(n+2))$ bits.
Merge sorting takes logarithmically many passes. The $O(n^2)$ stages
therefore take polynomial work per state. Multiplying the base
series takes polynomial time since the number of marks is fixed. Divide the assembled
coefficients exactly by $v!$ and
apply~\eqref{eq:euler} to finish the proof of Theorem~\ref{thm:hist}.

\subsection{The cost of listing cycle types}\label{sec:obstruction}

For even $n\ge4$, call a cycle type \emph{positive} if an automorphism
of a connected cubic graph on $n$ vertices has that type. Write $P(n)$
for the number of positive types and $M(n)$ for the largest number
realized by a single such graph. Zhu~\cite[Theorem~5.3]{Zhu} gives
the leading term of the logarithm of the analogous maximum for
bounded-degree trees and deduces a worst-case obstruction for
joint-degree matrices. We adapt the construction of~\cite[Appendix~A]{Zhu}
to make \emph{two} chains of lengths vary in one cubic graph. The
obstruction applies only to listing types individually.

\begin{proposition}\label{prop:many}
As $n$ tends to infinity through even integers, both $\log M(n)$ and
$\log P(n)$ equal
\[
                  \frac{\big(\log(n/\log n)\big)^2}{\log 2}
                         +O(\log n),
\]
where $\log$ denotes the natural logarithm.
\end{proposition}
\begin{proof}
Project a connected cubic graph onto the cycles of an automorphism.
Deleting the leaves of Lemma~\ref{lem:attachment} keeps this projection
connected, and a longest cycle survives. Thus all survivors have
the same odd part $b$, and any removed cycles
have odd part $b/3$, since $a$ in~\eqref{eq:attach} is one or two.
For fixed $b$ the possible lengths are $b2^d$ and, if $3\mid b$,
$(b/3)2^d$. At level $d$ there are at most two lengths, each at least
$2^d$. Weight a type of order $v$ by $e^{-xv}$, with $x=(\log n)/n$.
Allowing $n$ choices of $b$ and arbitrary multiplicities gives
\[
 M(n)\le P(n)\le n e^{xn}
        \prod_{0\le d\le\log_2 n}\big(1-e^{-x2^d}\big)^{-2}.
\]
For $y>0$, $-\log(1-e^{-y})\le\max(0,\log(1/y))+O(1)$, by considering
$y\le1$ and $y>1$ separately, using $1-e^{-y}\ge y/2$ in the first case.
With $A=\log(1/x)$, the log of the product is at most
\[
 2\sum_{0\le d\le A/\log 2}(A-d\log 2)+O(\log n)
       =A^2/\log 2+O(\log n).
\]

For the lower bound we use three copies of a path, with trees whose
leaves are either separate or shared. This lets us vary both
$3\cdot2^j$- and $2^j$-cycle counts. A \emph{cap} is $K_4$ with one
edge subdivided, attached by an edge from the new vertex. Give each
endpoint two caps. At each interior position of height $j\ge1$, join
each of the three corresponding path vertices to the root of its own
complete binary tree of height $j$.
\begin{itemize}
\item In kind I, replace each leaf by a separate cap with its new
vertex occupying the leaf position.
\item In kind II, identify the three copies of each leaf. Each shared
leaf has three distinct parents.
\end{itemize}
Including the three path vertices, these positions use respectively
$18\cdot2^j$ and $4\cdot2^j$ vertices. Indeed, each tree has $2^j-1$
nonleaves. The graph is simple and cubic, and one position of kind II
suffices to connect the paths.

Use $2^{t-j}$ positions of each kind at each height $1\le j\le t$.
The order is $22t2^t+66$, including the six endpoints and their caps.
For even $n\ge126$ take the largest $t\ge1$ with $22t2^t+66\le n-16$.

Add zero, one or two kind II positions of height one. The additions
$0,8,16$ cover all even residues modulo six, leaving a gap $6s\ge0$.
In one triple of corresponding endpoint caps replace $K_4$ by a cycle on $4+2s$ vertices
with its opposite matching, subdividing the same edge in all three copies.

Cyclically permute the three copies, fixing all shared leaves. Label
corresponding tree vertices at depth $d$ by the same residues modulo
$2^d$, with parent given by reduction. At any subset of the original
positions add one at each depth on all three trees, leaving the added
positions unshifted. The shifts agree on identified leaves and
carry corresponding cap vertices together. They preserve the parent
maps, fix the roots and commute with the rotation.
Thus the combined permutation is an automorphism.

Let $A_j,B_j$ be the numbers of chosen positions of kinds I and II
at height $j$. The cycle multiplicities at $1\le j\le t$ are
\[
 m_{2^j}=B_j,\qquad
 m_{3\cdot2^j}=5A_j+\sum_{k>j}(A_k+B_k).
\]
Indeed, the shared leaves of a chosen kind II position at height $j$
form one $2^j$-cycle, attached to their parents by a $(2,3)$ orbit.
At each chosen taller position the three sets of vertices at depth
$j$ form a single cycle since $3$ and $2^j$ are coprime.
At a chosen kind I position of height $j$, this gives five cycles,
one for each corresponding vertex of the caps. Unchosen positions and
endpoint caps supply only lengths one and three. Thus the type recovers
all the choices of numbers from the top down. This gives at least
$\prod_{j=1}^t(1+2^{t-j})^2\ge2^{t(t-1)}$ types.
By maximality $t2^t=\Theta(n)$, so
$t=\log_2(n/\log n)+O(1)$. This proves the lower bound.
\end{proof}

\section{A second proof by formal moments}\label{sec:mom}

Return to ordinary cubic graphs, with $U(z)=\sum u_jz^j$.
Give each cycle its own variable $x$ recording degree per vertex.
At length $i$ its internal factor is
\[
   I_i(x)=(1+x)^{\delta_i}(1+x^2)^{\lfloor(i-1)/2\rfloor},
          \qquad \delta_i=\ind_{2\mid i}.
\]
For distinct cycles of lengths $i,j$ with variables $x,y$, the joining
factor is $(1+x^{j/g}y^{i/g})^g$, with $g=\gcd(i,j)$. We seek degree
three in every variable in the product of these factors~\cite[(2.5)]{CX}.

We separate the cycle variables by writing the product as a formal
average. Inside the average there will be \emph{one factor per cycle}.
This lets us extract each coefficient separately and sum the
multiplicities in~\eqref{eq:cycle} by exponentiation.
A Gaussian average fits because the logarithm involves at most two
cycles per term, just the interactions produced by squaring a sum.

Getzler and Kapranov~\cite[(8.16)--Theorem~8.18]{GK}
use Gaussian moments with the same even-index shift for half-edge pairings,
allowing loops and multiple edges. Evnin and Horinouchi~\cite[\S2]{EH}
give a Gaussian representation for labeled regular graphs. We derive
the simple-graph corrections directly for arbitrary permutation cycles.

\subsection{Encoding the orbits}\label{sec:encoding}

For finitely supported lists of indeterminates $\lambda_i,\eta_i$,
define a rational linear functional $\E$ on polynomials in $G_i,H_i$,
$i\ge1$, by comparing coefficients in
\begin{equation}\label{eq:mgf}
 \E\exp\!\left(\sum_i (\lambda_i G_i+\eta_i H_i)\right)
  =\exp\!\left(\sum_i
       \left(\delta_i \lambda_i+\tfrac i2(\lambda_i^2-\eta_i^2)\right)\right).
\end{equation}
Moments of distinct symbols factor. The minus sign is formal.
We apply $\E$ coefficientwise. When averaging some symbols, their
parameters can be series of positive order with coefficients polynomial
in the other symbols. Each finite truncation uses only polynomial identities.

To see which symbols to share, consider the joining logarithm
$g\log(1+x^{j/g}y^{i/g})$. Its mixed powers $x^p y^q$ satisfy
$ip=jq$, since the two cycles count the same edges. Give $x^p/p$
the symbol $G_{ip}$. In the logarithm after averaging,
the square in~\eqref{eq:mgf} then gives a cross term precisely when
the indices agree. For the 2-cycle and 3-cycle of Section~\ref{sec:intro},
$G_6x^3/3$ and $G_6y^2/2$ give $6x^3y^2/(3\cdot2)=x^3y^2$.
We use $H_i$ for a sign correction at equal lengths.

\begin{lemma}\label{lem:mom}
Write
\[
  L_i(x)=G_i x+(G_{2i}/2+H_i-1-\delta_i)x^2+G_{3i}x^3/3 .
\]
For any list of cycles, $\E$ applied to the product of their
$\exp L_i(x)$ equals the product of the internal and joining factors
modulo the fourth power of each individual cycle variable.
\end{lemma}
\begin{proof}
Work modulo the fourth power of \emph{each} variable. After
applying~\eqref{eq:mgf}, take the logarithm. For a single cycle
$G_i,G_{2i},G_{3i}$ have means $\delta_i,1,\delta_i$, and the only
surviving square term is $ix^2/2$. The result is
\[
   \delta_i(x+x^3/3)+\left(\tfrac12+\tfrac i2-1-\delta_i\right)x^2
   =\delta_i\log(1+x)+\lfloor(i-1)/2\rfloor x^2=\log I_i(x).
\]
For two distinct cycles the
coefficient of $x^p y^q$, $1\le p,q\le3$, is
\[
          \ind_{ip=jq}\frac{ip}{pq}
             -i\,\ind_{i=j,\,p=q=2}.
\]
Indeed, $ip=jq$ means $p=\ell j/g,\ q=\ell i/g$ for an integer
$\ell\ge1$, so $ip/(pq)=g/\ell$. The only possible even $\ell$
is two with $i=j$ and $p=q=2$. Here the $H_i$ term changes
$i/2$ to $i/2-i=-i/2$. Thus the coefficient on this support is
$(-1)^{\ell+1}g/\ell$, as in $g\log(1+x^{j/g}y^{i/g})$.
Quadraticity excludes terms involving three or more cycles.
Exponentiating proves the identity.
\end{proof}

With only the $G$ terms we would get $(1-x^{j/g}y^{i/g})^{-g}$
between cycles and
$(1-x)^{-\delta_i}(1-x^2)^{-1-\lfloor(i-1)/2\rfloor}$ internally
through degree three per variable. These allow repetitions and one
loop orbit. Subtracting $(1+\delta_i)x^2$ removes loops and repeated
antipodal edges to this order. The $H_i$ correction excludes repeated
edges between cycles. Other repetitions cost at least four at one end.

Before averaging, each cycle variable occurs in just one factor. Extract
\[
 A_i=[x^3]\exp L_i(x)=G_i^3/6-(1+\delta_i)G_i
                    +G_iG_{2i}/2+G_iH_i+G_{3i}/3 .
\]
The multiplicity sum at $i$ in~\eqref{eq:cycle} becomes
$\sum_{m\ge0}(z^i A_i/i)^m/m!=\exp(z^i A_i/i)$.
Now apply the $H_i$ part of~\eqref{eq:mgf} with
$\eta_i=z^iG_i/i$. This adds $-z^{2i}G_i^2/(2i)$ to the exponent, giving
\begin{equation}\label{eq:gauss}
 U(z)=\E\exp\!\left[\sum_{i\ge1}\frac{z^i}{i}
    \left(\frac{G_i^3}{6}-(1+\delta_i)G_i
       +\frac{G_iG_{2i}}2+\frac{G_{3i}}3-\frac{z^iG_i^2}2\right)\right].
\end{equation}
Only lengths $i\le n$ contribute modulo $z^{n+1}$.
Without the two negative terms, \eqref{eq:gauss} counts cubic
multigraphs with loops allowed, as in Read~\cite[(8.1.1)]{ReadS}.

\subsection{Separate doubling chains}\label{sec:chains}

The term $z^iG_{3i}/(3i)$ contains no $G_i$, so we group it with
the other terms at index $3i$. Indices now label symbols and can
reach $3n$. Only $G_iG_{2i}$ couples distinct symbols. At index $i$
the local powers of $z$ have exponents $i,2i$ and, when $3\mid i$,
$i/3$. Their gcd is $i/a_i$ for $a_i=\gcd(i,3)$. Put $a=a_i$ and
$t=z^{i/a}$. Since $a_{2i}=a_i$, the child $2i$ uses $t^2$.

The coupling from $i/2$, if present, can insert powers of $G_i$.
For $r$ such insertions define the local polynomial and moment series
\begin{align}
 P_i(t,u)&=\frac1i\left[t^a\left(\frac{u^3}6-(1+\delta_i)u\right)
             -\frac{t^{2a}u^2}{2}+\ind_{a=3}\,tu\right],\label{eq:P}\\
 D_{i,r}(t)&=\E\big[G_i^r\exp P_i(t,G_i)\big].\label{eq:D}
\end{align}
For the tail $i,2i,4i,\ldots$ of a chain let $j_d=2^d i$, $x_d=t^{2^d}$ and define
\[
 F_{i,r}(t)=\E\!\left[G_i^r
  \exp\!\left(\sum_{d\ge0}\left(P_{j_d}(x_d,G_{j_d})
               +\frac{x_d^a G_{j_d}G_{2j_d}}{2j_d}\right)\right)\right].
\]
Expanding the first coupling gives terms
$t^{as}G_i^sG_{2i}^s/((2i)^s s!)$. Thus the local moment takes $r+s$
insertions and the child takes $s$. Factor the moments first between
$i$ and its child chain, then over the disjoint chains of odd bases.
\begin{align}
 F_{i,r}(t)&=\sum_{s\ge0}\frac{t^{as}}{(2i)^s s!}\,
                   D_{i,r+s}(t)\,F_{2i,s}(t^2), \label{eq:F}\\
 U(z)&=\prod_{b\ {\rm odd}}F_{b,0}(z^{b/a_b}).\label{eq:odd}
\end{align}

\paragraph{Finite ranges.}
For $1\le i\le3n$ keep $F_{i,r}$ for $0\le r\le R_i$, writing $m_i$
now for the truncation order in $t$. The parent coupling costs $i/2$
vertices per insertion when $i$ is even, and the child coupling costs
$i$. Thus we take
\begin{equation}\label{eq:ranges}
 m_i=\lfloor a_i n/i\rfloor,\qquad R_i=\delta_i\lfloor2n/i\rfloor,
 \qquad S_i=\lfloor n/i\rfloor .
\end{equation}
Odd bases need only $r=0$. For $2i\le3n$ we have
$s\le\lfloor m_i/a_i\rfloor=S_i=R_{2i}$ and child orders through
$m_{2i}=\lfloor m_i/2\rfloor$ suffice. If $2i>3n$, only
$F_{2i,0}(0)=1$ is needed.

Even at $m_i=0$, keep $F_{i,r}(0)=\E G_i^r$ for every requested $r$.
An even $i\in(n,2n]$ with $3\nmid i$ still supplies $\E G_i=1$.
Nor does $S_i=0$ exclude a child contribution at $s=0$. At $n=2$,
$m_3=2$ and $[t]F_{6,0}=1/6$. Together with the local
$\E G_3^2/18=1/6$ this gives $1/3$ at $z^2$ in base 3.
Only bases 1 and 3 matter at order two. Their linear terms vanish
by symmetry in $G_1$ and $G_3$. Since $u_2=0$, base 1 contributes $-1/3$.
Thus these signed factors can differ from the nonnegative survivor
series of Section~\ref{sec:window}. Keep odd bases through $3n$
in~\eqref{eq:odd}.

\paragraph{Local recurrence.}
Suppress the index $i$ and write $m=m_i$, $R=R_i$, $S=S_i$,
$d_{r,k}=[t^k]D_{i,r}(t)$ and $P_i=\sum_{j,h}P_{j,h}t^ju^h$.
At order zero $d_{r,0}=\mu_r=\E G_i^r$. Differentiating the generating
function $\exp(\delta_i\lambda+i\lambda^2/2)$ gives
\[
 \mu_0=1,\qquad \mu_1=\delta_i,\qquad
 \mu_{r+1}=\delta_i\mu_r+ir\mu_{r-1}\quad(r\ge1).
\]
Differentiating~\eqref{eq:D} in $t$ gives
\begin{equation}\label{eq:local}
   k d_{r,k}=\sum_{j=1}^k\sum_{h=1}^3
               jP_{j,h}\,d_{r+h,k-j}\qquad (1\le k\le m).
\end{equation}
Skip zero $P_{j,h}$. At order $k$ keep $0\le r\le R+S+3(m-k)$.
Each term raises the insertion index by $h\le3$ and lowers the
order by $j\ge1$, so
$r+h\le R+S+3(m-(k-j))$. Since $R\le2m+1$ and $S\le m$, the array
has $O((1+m)^2)$ entries.

\section{The bit cost of the cubic lists}\label{sec:bits}

\subsection{An exact integer transfer}\label{sec:scale}

Multiply order-$k$ coefficients of $D_{i,r}$ and $F_{i,r}$ by
$W_i(k)=(6i)^k k!$. The moments at zero are integral. Since
$6iP_{j,h}$ is integral, this scale clears the division by $k$
in~\eqref{eq:local} and gives integer multipliers
\[
              j\frac{(k-1)!}{(k-j)!}(6i)^jP_{j,h}.
\]
For local order $l$, child order $q$
and coupling order $s$, the output order is $k=l+2q+as$.
The multiplier in~\eqref{eq:F} becomes
\begin{equation}\label{eq:mult}
 \frac{W_i(k)}{W_i(l)W_{2i}(q)(2i)^s s!}
  =\frac{k!}{l!\,q!\,s!}\,(3i)^q\big[3(6i)^{a-1}\big]^s .
\end{equation}
Since $k\ge l+q+s$, this is integral, proving the scaling by induction
from the ends of the chains. With powers and factorials tabulated,
the four indices $r,s,l,q$ give $O(\sum_{i\le3n}(1+m_i)^4)=O(n^4)$
integer operations, enough also for the local tables, ordinary products
at the bases and connected conversion.

\begin{lemma}\label{lem:height}
At index $i$ write $M=1+m_i$. The scaled entries and intermediate
integers of the local and direct transfer recurrences require
$O(M\log(n+2))$ bits.
\end{lemma}
\begin{proof}
Bound absolute weights in the defining series before cancellation.
Only $O(1+\log M)$ depths contribute through order $m_i$, since
depth $d$ costs at least $2^d$ in $t$-degree. Each offers boundedly
many monomials with bounded coefficients. Each term in the expansion
uses at most $m_i$ monomials, all of positive order. Even counting
ordered choices and dropping factorial divisors gives $(n+2)^{O(M)}$
before moments.

Each monomial contributes at most three to the degree in the $G$'s.
At order $k$ this degree, including auxiliary insertions, is at most
$R+S+3(m-k)+3k\le6m+1$. An inserted power uses $G_i$ with $i\le3n$.
A local term at index $j=j_d$ costs at least $j/3$ in $z$-degree, so $j\le3n$.
A coupling at $j$ costs $j$ and reaches $2j\le2n$. Thus the moment
recurrence gives
$|\E G_j^h|\le(n+2)^{O(h)}$ for $h=O(M)$. Multiplying over symbols
preserves the bound $(n+2)^{O(M)}$. Also $W_i(m_i)\le(18n)^{m_i}$
since $im_i\le3n$.
Each recurrence term uses boundedly many such factors, factorials or
powers of this bit size. Polynomially many summands per entry leave
partial sums and temporary products within the bound.
\end{proof}

\subsection{One bivariate product per index}\label{sec:pack}

In~\eqref{eq:F} the orders add. Reversing the child index turns the
difference $j-s=r$ into a sum as well. With $f_{s,q}=[t^q]F_{2i,s}(t)$
in the child's own variable, form
\begin{align*}
 A(t,y)&=\sum_{j=0}^{R+S}\sum_{l=0}^m d_{j,l}\,t^l y^j,\\
 B(t,y)&=\sum_{s=0}^S\ \sum_{\substack{q\ge0\\as+2q\le m}}
                  \frac{f_{s,q}}{(2i)^s s!}\,t^{as+2q} y^{S-s}.
\end{align*}
Since $j+(S-s)=S+r$ selects $j=r+s$, we have
$[t^k y^{S+r}]AB=[t^k]F_{i,r}(t)$ for $0\le k\le m$, $0\le r\le R$.

Discard $as+2q>m$ \emph{before} clearing denominators. Such terms
cannot contribute. With $W=W_i(m)$ both $WA$ and $WB$ are integral.
Indeed, $W_i(l)\mid W$ and, by~\eqref{eq:mult} at $l=0$,
\[
           W_{2i}(q)(2i)^s s!\ \mid\ W_i(as+2q)\ \mid\ W.
\]
Without truncation, at
$n=2,i=1,s=2,q=1$ we have $[t]F_{2,2}=3/2$. The resulting
$t^4$ coefficient $3/16$ times $W_1(2)=72$ is $27/2$.

We use quasilinear integer multiplication on tapes~\cite[Theorem~1.1]{HvH}.
Exact division on $L$ bits costs the same up to logarithmic factors.
Take absolute values and strip the divisor's power of two from both
operands. Invert its odd part $d$ modulo $2^L$. Starting at one,
$x\mapsto x(2-dx)$ squares the error $1-dx$, doubling precision.
Use least nonnegative residues throughout. For reduced dividend $v$
the quotient is $vx\bmod 2^L$, since it fits in $L$ bits. Restore the sign.

The largest absolute coefficients $A_*,B_*$ of $WA,WB$ are at
least $W$ by their order-zero terms. Split both polynomials by sign.
Choose the least power of two $T>(m+1)(R+S+1) A_*B_*$. Each input
coefficient fits in one digit, as does each coefficient of the four
unsigned products by counting terms from the first factor. Substitute
$t=T,\ y=T^{2m+1}$. Product degrees are at most $2m$ in $t$ and
$R+2S$ in $y$, so there are neither collisions of positions nor
carries. Decode the four products and combine signs. At a retained
position of order $k$, divide the resulting integer exactly by
$W^2/W_i(k)$ to recover the scaled output. Integrality follows
from~\eqref{eq:mult}.

Write $M=1+m$. By Lemma~\ref{lem:height} and the bound on $W$,
each of $O(M^2)$ positions uses $O(M\log(n+2))$ bits. Concatenate
and split fixed-width blocks. The packed integers have
$O(M^3\log(n+2))$ bits, so multiplication costs $\soft(M^3)$,
with logarithms in $n+2$ understood.

For each odd $b\le3n$, start at the largest $i=2^db\le3n$ and halve
down to $b$, retaining the preceding child table. At each index
tabulate the $O(M)$ moments, powers and factorials locally.
Since $j\le2a\le6$ in~\eqref{eq:local}, scan shifted copies of the
last six orders, one per nonzero $P_{j,h}$, at most four. Write out
entries as needed. To look up tabulated factors on tapes, sort
requests by factor index, copy each factor to its requests
in a scan and sort by destination. Deterministic merge sorts on tapes
take logarithmically many passes. Each position needs only boundedly
many multiplications and exact divisions, so preparation and decoding
also cost $\soft(M^3)$. Summing gives $\soft(n^3)$, since
$1+m_i\le6n/i$ for $i\le3n$ and $\sum_{i\ge1}i^{-3}<\infty$.

\subsection{Assembling the lists}\label{sec:finish}

Use the common denominator $W_b(m_b)$ for each odd-base factor
in~\eqref{eq:odd}. In any prefix product, denominators and integer
numerator coefficients take $O(n\log^2(n+2))$ bits. Indeed
$\sum_{b\le3n}(1+m_b)=O(n\log(n+2))$, and the sum of absolute
coefficients of a truncated product is at most the product of these sums.
Each factor has at most $n+1$ coefficients, bounded after clearing
by Lemma~\ref{lem:height} and the bound on $W$.

Pack in one variable as above, allowing $n+1$ summands per coefficient
and degree $2n$ before truncation. Each of $O(n)$ products costs
$\soft(n^2)$ bit operations. Divide by the final denominator exactly,
since $U$ counts classes. For~\eqref{eq:euler} scan the lists in
opposite directions for each convolution and scan for proper divisors.
Its $O(n^2)$ operations on $O(n\log(n+2))$-bit integers fit the
$\soft(n^3)$ bit bound, proving Theorem~\ref{thm:cubic}.

\section{Finite checks}\label{sec:finite}

Here are the first counts at even orders. At eight vertices the only
disconnected class consists of two copies of $K_4$.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$j$ &0&2&4&6&8&10&12&14&16&18&20\\
\midrule
$u_j$ &1&0&1&2&6&21&94&540&4207&42110&516344\\
$c_j$ &0&0&1&2&5&19&85&509&4060&41301&510489\\
\bottomrule
\end{tabular}
\end{center}

The separate computational supplement (\texttt{cubic-supplement.zip})
contains both lists through 1000, programs and derivations. The global
program evaluates~\eqref{eq:F} with the truncation of
Section~\ref{sec:pack}. The local program starts from
Lemma~\ref{lem:attachment} and uses moments within individual lengths.
The supplement relates the two recurrences by a change of variables.
Both programs use number-theoretic transforms over prime fields and
check the orders of roots of unity by powering. Their primes exceed
the transform lengths and every prime divisor of the recurrence
denominators. Theorem~\ref{thm:cubic} requires no supply of transform primes.

For even $j\ge4$ a convenient upper bound is
\begin{equation}\label{eq:crt}
 c_j\ \le\
 \frac{(3j)!}{2^{3j/2}(3j/2)!\,6^j}\,
 \frac{6j\,2^{\lfloor(j-4)/2\rfloor}}{j!}.
\end{equation}
Give each labeled vertex three distinguishable stubs and pair all
$3j$ stubs. Each labeled simple cubic graph occurs $6^j$ times,
giving the first factor as a labeled upper bound. For a connected
graph an automorphism has at most $6j$
choices for the images of a root and its ordered neighbors. In
breadth-first order each vertex processed after the root already has a
mapped neighbor. A choice arises only with two fresh neighbors and fixes
both images, hence at most $\lfloor(j-4)/2\rfloor$ binary choices.
Orbit-stabilizer gives~\eqref{eq:crt}. See also Wormald's divisibility
result~\cite{Wormald}.

The global program uses distinct primes whose product exceeds the
largest floor of the right side of~\eqref{eq:crt} through the cutoff.
This determines the nonnegative connected counts by the Chinese
remainder theorem. It recovers totals by~\eqref{eq:euler} in reverse
and checks both lists modulo every prime and a further held-out prime.
The local program reconstructs both lists directly. Its prime product
exceeds the largest floor of the first factor alone, which bounds
either count since each class has a labeled representative.

\paragraph{Comparison of computations.}
The global program with two disjoint prime sets and the local program
with a third gave identical tables through 1000. The direct integer
and packed calculations, both based on~\eqref{eq:gauss}, matched the
table through 160 and 64, respectively. A nonnegative orbit calculation
without moments agreed through 160.
Direct relabeling and connectivity tests cover orders through eight.
Both lists agree with~\cite{OEIS} at positive even orders through 40
(A002851 takes $c_0=1$). All 40 connected counts from 4 through 82
agree with Zhu~\cite[Table~11]{Zhu}.

\pagebreak[3]
\end{document}